\documentclass[10pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.28in,textheight=9.04in,top=1.00in,headheight=14pt,headsep=17pt,footskip=30pt]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,titlesec}
\usepackage{hyperref}
\definecolor{ink}{HTML}{153C52}
\definecolor{accent}{HTML}{00655F}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdfauthor={James Kurz},pdftitle={Pair-Marginal Extension and Fractional Clique Decompositions of Partite Graphs},
 pdfsubject={Combinatorics and probability. CC BY 4.0}}
\renewcommand{\headrulewidth}{0.3pt}
\titleformat{\section}{\color{ink}\large\bfseries}{\thesection}{0.65em}{}
\titleformat{\subsection}{\color{ink}\normalsize\bfseries}{\thesubsection}{0.6em}{}
\titlespacing*{\section}{0pt}{13pt plus 2pt}{6pt}
\titlespacing*{\subsection}{0pt}{10pt plus 1pt}{4pt}
\newtheorem{thm}{Theorem}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\dd}{\widehat\delta}
\newcommand{\Dhar}{\widetilde D_r}
\newcommand{\BH}{\widetilde B_r}
\newcommand{\Er}{E_r}
\newcommand{\PP}{\mathbb P}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\SA}{\mathrm{SA}_2}
\newcommand{\TD}{\mathrm{TD}}
\newcommand{\OA}{\mathrm{OA}}
\newcommand{\para}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\begin{document}
\fancypagestyle{opening}{
  \fancyhf{}\renewcommand{\headrulewidth}{0pt}
  \fancyfoot[C]{\small\thepage}
  \fancyfoot[L]{\footnotesize\copyright\ 2026 James Kurz}
  \fancyfoot[R]{\footnotesize\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}}
\thispagestyle{opening}
\begin{center}
{\LARGE\bfseries\color{ink} Pair-Marginal Extension and Fractional\\[3pt]
Clique Decompositions of Partite Graphs\par}
\vspace{10pt}
{\large James Kurz}\\[3pt]
Independent Researcher \quad
\href{mailto:james.kurz@gmail.com}{\texttt{james.kurz@gmail.com}}\\[2pt]
{\small\href{https://orcid.org/0009-0005-1784-7675}{ORCID 0009-0005-1784-7675}}
\end{center}
\begin{quotation}\small\noindent
\textbf{Abstract.}
For every $r\ge3$ and every part size $n$, a locally balanced $r$-partite graph
has a fractional $K_r$-decomposition if its partite minimum degree is at least
$(1-1/(9r-8))n$. A refinement replaces $9r-8$ by $8r+O(\log r)$. For $r\ge4$
this raises the sufficient missing fraction from the order $1/r^2$ of Longbrake,
Simkin, Yepremyan and Zheng to $1/r$. That order is optimal, since some graphs with
missing fraction $1/(r-1)$ contain no transversal clique. The proof rests on
an extension theorem for finite probability spaces. Consistent pair laws have a
common joint law whenever every pair density is at most $1+1/B$, where
$B=4r+O(\log r)$. We solve a linear system on three coordinates, and fixing one
coordinate then increases the excess above independence by only a quadratic term.
For fixed $r\ge4$ and large $n$, a theorem of Barber, K\"uhn, Lo, Osthus and
Taylor gives exact $K_r$-decompositions under the refined degree bound. As a result,
$r-2$ partial mutually orthogonal Latin squares can be completed at load
$n/(10r)$, and at load $(7/64+o(1))n/r$ as $r\to\infty$. If every occupied cell
is full, load $n/(8r+O(\log r))$ suffices. We also treat graphs without parts,
transversal designs, Sherali--Adams relaxations and copulas. Lean verifies the
extension theorem, the fractional decomposition and the optimal order. The integral
results use the cited theorem and are proved in the text.
\end{quotation}

\section{Introduction and main results}
A transversal chooses one vertex from each of $r$ parts. How many edges can
each vertex lose to each other part while the surviving edges can still be covered
exactly once by weighted transversal cliques? The answer, up to a constant
factor, is $n/r$ for parts of size $n$. The essential step is to prescribe
the distribution of every pair of choices simultaneously.

Let $G$ be a simple $r$-partite graph on $V_1,\ldots,V_r$ with $|V_i|=n$.
It is \emph{locally balanced} if, for each $x\in V_i$, the number
$d_x=|N(x)\cap V_j|$ is independent of $j\ne i$. Write $\dd(G)=\min_x d_x$
in this case. A \emph{fractional decomposition} assigns nonnegative weights
to the copies of $K_r$ so that the weights on copies containing each edge
sum to one. Summing over the edges from $x$ to $V_j$ gives the total weight
of cliques through $x$ for every $j\ne i$. Thus local balance is necessary.

For $r\ge3$ write
\[
 H_r=\sum_{j=3}^{r-1}\frac1j,\qquad D_r=9r-8,\qquad
 \Dhar=8r-8+4H_r,
\]
where $H_3=0$. The harmonic sum is $O(\log r)$ by integral comparison.
\begin{thm}[Fractional decomposition]\label{graph}
Let $r\ge3$ and $n\ge1$. A locally balanced graph as above admits a fractional
$K_r$-decomposition whenever
\[
 \dd(G)\ge (1-1/D)n
 \qquad\text{for either } D=D_r\text{ or } D=\Dhar .
\]
\end{thm}
\noindent
The missing fraction $1/(r-1)$ can already preclude every transversal
clique. Section~\ref{obstruction} proves this and the matching order bound.
Section~\ref{fractional} treats graphs without parts and other patterns.
Section~\ref{integral} gives exact decompositions at the harmonic threshold, for
fixed $r$ and sufficiently large $n$, and completes partial Latin squares.

\subsection{From pair laws to cliques}
Let $(X_i,\mu_i)$ be finite probability spaces, $1\le i\le r$.
We write $dx$ for integration against the law of the space containing $x$,
regarding the spaces as disjoint. For points in distinct spaces write
$W_{xy}=W_{ij}(x,y)$. The requirements are
\begin{equation}\label{rows}
 W_{xy}=W_{yx}\ge0,\qquad \int W_{xy}\,dy=1
 \quad\text{for every $x$ and every other space.}
\end{equation}
They impose no condition on diagonal blocks. Atoms of mass zero are allowed,
with \eqref{rows} still imposed there. The pair law is $W_{xy}\,dx\,dy$.

\begin{thm}[Pair-marginal extension]\label{pair}
Let $r\ge3$ and assume \eqref{rows}. Define
\[
 B_r=\frac{9r}{2}-5,\qquad \BH=4r-5+2H_r .
\]
For either $B=B_r$ or $B=\BH$, if $W_{xy}\le1+1/B$ on every pair of
distinct spaces, there is a probability law $\PP$ on $\prod_i X_i$ with
singletons $\mu_i$ and
\[
 \PP(t_i=x,t_j=y)=\mu_i(x)\mu_j(y)W_{xy}\qquad(i\ne j).
\]
\end{thm}

The one-sided hypothesis matters. A pair can have probability zero, and the
construction must then give mass zero to every tuple containing it. Even in
the graph application the nonzero densities can vary with both endpoints.

\begin{proof}[Proof of Theorem~\ref{graph} from Theorem~\ref{pair}]
The hypothesis gives $d_x\ge(1-1/D)n>0$ for every vertex $x$.
By local balance, counting the edges between parts $i$ and $j$ from their
two ends gives
\[
 \sum_{x\in V_i}d_x=e(V_i,V_j)=\sum_{y\in V_j}d_y .
\]
The left side does not involve $j$, so this number is the same for every pair of
parts. Call it $m_0$. It is positive because every $d_x$ is.
On the parts and between them take
\[
 \mu_i(x)=\frac{d_x}{m_0},\qquad
 W_{xy}=\frac{m_0}{d_xd_y}\,\mathbf 1_{\{xy\in E(G)\}} .
\]
Every neighbor contributes $1/d_x$ to the row sum at $x$. Also $m_0\le n^2$,
so $W_{xy}\le(1-1/D)^{-2}$. For $D=2B+2$ this is at most $1+1/B$, since
\[
 \frac{1}{(1-1/D)^{-2}-1}=\frac{(D-1)^2}{2D-1}
 =\frac{D-2}{2}+\frac D{2(2D-1)} .
\]
The two choices of $B$ give precisely the two denominators of
Theorem~\ref{graph}. Each edge has probability $1/m_0$ under the resulting
pair law. Every nonedge has probability zero, so nonnegativity excludes
each tuple containing one. Give the clique represented by $t$ weight
$m_0\PP(t)$. The order of the parts represents each clique just once.
\end{proof}
The division by $d_x$ and $m_0$ is the only place where positivity is needed.
The argument uses the degree condition only through $m_0/(d_xd_y)\le1+1/B$. As
$m_0\le n^2$, it therefore proves the slightly stronger statement that
\begin{equation}\label{sharp}
 \dd(G)\ge\sqrt{\frac{B}{B+1}}\;n
\end{equation}
suffices, for either $B=B_r$ or $B=\BH$. This small gain is what
yields exact decompositions at the harmonic threshold in Section~\ref{integral}.

\subsection{Context and proof strategy}
Montgomery~\cite{partite} obtained a sufficient partite deficit of order
$r^{-3}$. Longbrake, Simkin, Yepremyan and Zheng~\cite[Theorem 1.1]{lsyz}
proved the bound $1/(30r^2)$ for sufficiently large $n$. Table~\ref{compare}
compares it with Theorem~\ref{graph}, which holds for every $n$.
For tripartite triangles see Bowditch and Dukes~\cite{bd}
and the stronger asymptotic threshold below $0.769$ of Allsop et al.~\cite{ab}.
For ordinary graphs Montgomery~\cite{ordinary} already obtained order $1/r$.
The passage between fractional and exact thresholds in that setting is
studied in~\cite{gklmo}. For the broader design problem see~\cite{gklo}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrrr@{}}
\toprule
$r$ & Deficit in~\cite{lsyz} & Harmonic deficit & Ratio $30r^2/\Dhar$\\
\midrule
4 & $1/480$ & $1/25.33$ & 18.9\\
5 & $1/750$ & $1/34.33$ & 21.8\\
10 & $1/3000$ & $1/77.32$ & 38.8\\
20 & $1/12000$ & $1/160.19$ & 74.9\\
50 & $1/75000$ & $1/403.92$ & 185.7\\
100 & $1/300000$ & $1/806.71$ & 371.9\\
\bottomrule
\end{tabular}
\caption{Sufficient missing fractions, with $\Dhar$ rounded to two decimals. The
authors of~\cite{lsyz} remark that their constant $30$ can be lowered to $18$. That
would multiply the ratios by $3/5$.}\label{compare}
\end{table}

Theorem~\ref{pair} is an instance of the marginal problem, which asks when laws
prescribed on overlapping sets of coordinates have a common extension. Vorob'ev~\cite{vorobev}
characterized the systems of coordinate sets for which consistency alone suffices.
The pairs from three or more coordinates are not such a system. See also
Kellerer~\cite{kellerer}. An upper bound on the pair densities replaces the
missing structural condition here.

The proof fixes the first coordinate and treats every
other pair separately. Each triple must produce the same conditional
singleton law for a given partner. The difficulty is controlling the new
pair densities through $r-3$ repetitions. If the initial cap is $1+a$,
the next cap will be $1+a+O(a^2)$. Thus the reciprocal excess loses only
a bounded amount per step. Sections~\ref{operator}--\ref{induction} give the proof.

\para{Where $8r$ comes from.}
On three coordinates we multiply the product $W_{xy}W_{xz}W_{yz}$ by a
factor $1+b_{xy}+b_{xz}+b_{yz}$. To leading order each correction is at most
$a^2$, plus $a^2/3$ from restoring the total mass. The three corrections raise the
excess from $a$ to $a+3\cdot\frac43a^2=a+4a^2$, so $1/a$ drops by about $4$
whenever a coordinate is fixed. After $r$ coordinates the admissible cap is about
$1+1/(4r)$. Passing from degrees to densities squares $1-1/D$, which doubles
$4r$ to $8r$. The harmonic sum collects the lower-order losses.

\para{Relation to the hypergraph problem.}
A companion paper~\cite{companion} treats fractional clique decompositions of
$k$-uniform hypergraphs without parts, for every $k\ge2$. It uses a random partial
transversal with prescribed inclusion probabilities. That law does not prescribe the
pair marginals of full transversals, which the present problem requires and the
linear system on three coordinates supplies. In the other direction,
Corollary~\ref{noparts} deduces a bound for graphs without parts from
the partite theorem.

\section{A linear operator on three spaces}\label{operator}
Fix spaces $X,Y,Z$ and suppose $W\le h=1+a$, where $0<a\le1/7$.
The letters $x,y,z$ rotate with the spaces. Put
\[
 A_{xy}=h-W_{xy},\qquad k=1-a^2,\qquad L_{xy}=\int A_{xz}A_{yz}\,dz .
\]
Then $0\le A\le h$ and $\int A_{xy}\,dy=a$. Expansion and a change of
summation order give
\begin{equation}\label{overlap}
 \int W_{xz}W_{yz}\,dz=k+L_{xy},\qquad
 0\le L_{xy}\le ha,\qquad \int L_{xy}\,dy=a^2 .
\end{equation}
Let $\mathcal V$ consist of real functions $b$ on the three unordered pair
blocks, including pairs of density zero, satisfying at each point
\[
 s_x:=\int W_{xy}b_{xy}\,dy=\int W_{xz}b_{xz}\,dz .
\]
The mean $s=\int s_x\,dx$ is common to the three spaces by symmetry.
For $\lambda=0,1$ seek a signed density with pair densities $\lambda W$ of the form
\begin{equation}\label{triple}
 T=W_{xy}W_{xz}W_{yz}(\lambda+b_{xy}+b_{xz}+b_{yz}).
\end{equation}
Impose on \emph{every} pair the equation
\begin{equation}\label{system}
 (\mathcal Lb)_{xy}:=(k+L_{xy})b_{xy}+
 \int W_{xz}W_{yz}(b_{xz}+b_{yz})\,dz=\lambda(a^2-L_{xy}).
\end{equation}
Multiplication by $W_{xy}$ gives exactly the desired marginal equation.
In particular $W_{xy}(\mathcal Lb)_{xy}$ is the $xy$ marginal of \eqref{triple}
at $\lambda=0$, and the same holds for the other two pairs. The operator $\mathcal L$
maps $\mathcal V$ into $\mathcal V$ because the two singleton integrals at $x$,
\[
 \int W_{xy}(\mathcal Lb)_{xy}\,dy=\iint T\,dy\,dz=\int W_{xz}(\mathcal Lb)_{xz}\,dz ,
\]
both equal the integral of the signed triple density over the other two coordinates. Likewise
$W_{xy}(a^2-L_{xy})$ is the difference between $W_{xy}$ and the corresponding
marginal of the uncorrected product. Hence the right side belongs to
$\mathcal V$. Injectivity will suffice by finite dimension.

\section{Two-sided estimates and invertibility}
For any solution in $\mathcal V$, take extrema over all three blocks or spaces,
\[
 P=\max(0,\max b),\quad N=\max(0,\max(-b)),\quad m=\min s_x,\quad M=\max s_x.
\]
In the integral with $b_{xz}$ expand $W_{yz}=h-A_{yz}$. The result lies
between $hs_x-haP$ and $hs_x+haN$ since $\int W_{xz}A_{yz}\,dz\le ha$.
Do the same for $b_{yz}$. As $-a\le a^2-L_{xy}\le a^2$, the extremal pairs give
\begin{equation}\label{ext}
 (k-2ha)P\le\lambda a^2-2hm,\qquad
 (k-2ha)N\le\lambda a+2hM .
\end{equation}
If $P=0$ then $b\le0$ and $m\le0$. If $N=0$ then $M\ge0$.

The uncorrected singleton density at $x$ is $1+e_x$, where
$e_x=-a^2+\int W_{xy}L_{xy}\,dy\in[-a^2,a^3]$ by \eqref{overlap}.
Write $I=[-ha^2N,ha^2P]$. In the total integral of \eqref{triple} each
correction contributes $ks$ plus an error in $I$, since
$\iint W_{xy}L_{xy}\,dx\,dy\le ha^2$. Their sum is $-\lambda\int e_x\,dx$, so
\begin{equation}\label{mean}
 -s\le u:=\frac{\lambda a^3/3+ha^2P}{k},\qquad
 s\le v:=\frac{\lambda a^2/3+ha^2N}{k}.
\end{equation}
At fixed $x$ the incident terms each give $ks_x$ plus an error in $I$.
Expanding $(h-A_{xy})(h-A_{xz})$ in the opposite term gives
\[
 h^2s-h\int A_{xy}s_y\,dy-h\int A_{xz}s_z\,dz+
 \iint A_{xy}A_{xz}W_{yz}b_{yz}\,dy\,dz .
\]
The last term belongs to $I$ since $\iint A_{xy}A_{xz}\,dy\,dz=a^2$.

At $s_x=m$, the bounds $s_y\ge m$ and $s_z\ge m$ make each term
with coefficient $-h$ at most $-ham$. The correction sum $-\lambda e_x$ is at least
$-\lambda a^3$. At $s_x=M$, use $s_y\le M$ and $s_z\le M$ to bound each
such term below by $-haM$, and $-\lambda e_x\le\lambda a^2$. Thus
\begin{equation}\label{one}
 -m\le\frac{\lambda a^3+3ha^2P+h^2v}{2(k-ha)},\qquad
 M\le\frac{\lambda a^2+3ha^2N+h^2u}{2(k-ha)} .
\end{equation}
Here $k-ha=h(1-2a)>0$. Also $k=h(1-a)$ and $k-2ha=h(1-3a)$.
Substitute \eqref{mean} and \eqref{one} into \eqref{ext}. The denominators
$k-ha$ and $k$ have product $h^2(1-2a)(1-a)$. One factor $h$ cancels against the
coefficient $2h$ in \eqref{ext} and the other against $h^2$ in \eqref{one}.
Multiplying by the remaining $(1-2a)(1-a)>0$ gives
\begin{align*}
 h(1-a)(1-2a)(1-3a)P&\le\lambda a^2(1-2a)(1-a)+(1-a)(\lambda a^3+3ha^2P)
   +h\bigl(\tfrac13\lambda a^2+ha^2N\bigr),\\
 h(1-a)(1-2a)(1-3a)N&\le\lambda a(1-2a)(1-a)+(1-a)(\lambda a^2+3ha^2N)
   +h\bigl(\tfrac13\lambda a^3+ha^2P\bigr).
\end{align*}
Collecting $P$ and $N$, and using $(1-2a)(1-3a)-3a^2=1-5a+3a^2$, we obtain
$FP-JN\le\lambda p$ and $FN-JP\le\lambda q$, with
\[
 \begin{aligned}
 F&=h(1-a)(1-5a+3a^2), &J&=h^2a^2,\\
 p&=a^2((1-a)^2+h/3), &q&=a(1-a)^2+ha^3/3 .
 \end{aligned}
\]
Put $R=F^2-J^2$, $U=Fp+Jq$, $V=Fq+Jp$ and $w=aR+3hU$.
We give all the sign checks together. For a list $c=(c_0,\ldots,c_d)$ set
$[c]_\beta=\sum_{i=0}^d c_i a^i(1-\beta a)^{d-i}$. Direct expansion gives
\begin{align*}
 F-J &= h[1,15,70,94]_7,\\
 R-3V &= h(1-2a)[1,30,355,2066,5906,6750,696]_7,\\
 aR-(1-a(4+7a))w &= a^3h^2(1-2a)[1,16,112,512,1204]_7,\\
 aR-(1-9a/2)w &= \tfrac12 a^2h^2(1-2a)[1,34,386,1518,656]_{13}.
\end{align*}
Each right side is positive for $0<a\le1/\beta$ with its indicated subscript.
Thus $F>J\ge0$. The inverse matrix has rows $(F,J)/R$ and $(J,F)/R$, so
\begin{equation}\label{pn}
 P\le\lambda U/R,\qquad N\le\lambda V/R .
\end{equation}
At $\lambda=0$ this proves injectivity. At $\lambda=1$ a solution therefore
exists, and $3N\le3V/R<1$. Hence \eqref{triple} is nonnegative. Its pair
marginals give total mass one.

\section{Conditioning and extension}\label{induction}
For a fixed $x$ use laws $W_{xy}\,dy$ and $W_{xz}\,dz$ and density
\[
 W^x_{yz}=W_{yz}(1+b_{xy}+b_{xz}+b_{yz})\le h(1+3U/R)=1+w/R .
\]
By \eqref{system} for $xy$, $\int W^x_{yz} W_{xz}\,dz=1$ even if $W_{xy}=0$.
The $xz$ equation gives the other row identity. The $yz$ equation gives
$\int W_{xy}W_{xz}W^x_{yz}\,dx=W_{yz}$. No division by a pair density occurs.
The last two sign checks, divided by $aw>0$, give the loss bounds
\[
 \frac1a-\frac Rw\le 4+7a\quad(a\le1/7),\qquad
 \frac1a-\frac Rw\le 9/2\quad(a\le1/13).
\]

For $r=3$ the triangle suffices since $B_3=17/2$ and $\widetilde B_3=7$.
For $r\ge4$ take $a=1/B_r$ or $1/\BH$. In the first case $B_r\ge13$ and
$B_r-B_{r-1}=9/2$. In the second,
\[
 4+7a\le4+\frac7{4r-5}\le4+\frac2{r-1}
       =\BH-\widetilde B_{r-1}.
\]
Thus $w/R$ is at most the next allowed excess in either case.
Solve one triangle on $1,i,j$ for each $1<i<j$. Given $x\in X_1$ the law
$W_{xy}\,dy$ on $X_i$ is independent of the partner. Apply induction to these
laws and the conditional densities, then mix over $x$ with law $\mu_1$.
The tilted singletons give the pairs with coordinate $1$, and the integral
identity for $yz$ recovers every other pair. This proves Theorem~\ref{pair}.
\hfill$\square$

\section{The obstruction and the optimal order}\label{obstruction}
Let $\Delta(r)$ be the supremum of the real numbers $\delta$ for which
$\dd(G)\ge(1-\delta)n$ guarantees a fractional decomposition for every
locally balanced $G$ with $r$ equal parts of any positive size.
Allowing empty parts adds only a vacuous case.
\begin{thm}[Order of the uniform deficit]\label{order}
For $r\ge3$,
\[
 \frac1{9r-8}\le\frac1{\Dhar}\le\Delta(r)\le\frac1{r-1}.
 \qquad\text{In particular}\qquad \Delta(r)=\Theta(1/r).
\]
\end{thm}
\begin{proof}
Theorem~\ref{graph} gives both guarantees. Indeed $D_r-\Dhar=r-4H_r$
is positive at $r=3,4$ and its increment $1-4/r$ is nonnegative thereafter.
For any integer $k\ge1$ put $k$ vertices of each of $r-1$ colors in each part,
so $n=(r-1)k$. Join vertices precisely when both parts and colors differ.
Every vertex has $(r-2)k=(1-1/(r-1))n$ neighbors in each other part.
A transversal clique would assign distinct colors to all $r$ parts.
This is impossible, yet there are edges. The guarantee therefore fails at
$1/(r-1)$ and above. The bounds lie between $1/(9r)$ and $2/r$.
\end{proof}

The obstruction gives a lower bound on the required \emph{degree} and an upper
bound on the tolerable \emph{deficit}. It matches the order only, and stronger
constants are known. Our colored graph is the starting point of Barber, K\"uhn,
Lo, Osthus and Taylor~\cite[Proposition 3.1]{bk}, who add regular graphs inside
the color classes. Every transversal clique must then use an added edge, and counting
edges gives $\Delta(r)\le1/(r+1)$. For $r\ge4$ the partite examples of Delcourt,
Henderson, Lesgourgues and Postle~\cite[Theorem 1.7]{dhlp}, obtained through
Montgomery's reduction~\cite{partite}, improve the constant further. The graphs above have the
separate feature that they contain no transversal clique at all.

Because $k$ is arbitrary, the obstruction also applies to guarantees
restricted to sufficiently large $n$. Passing from a bound
uniform in $n$ to an asymptotic degree threshold therefore cannot change the order
of the allowed deficit.

\begin{prop}[Order of the density cap]\label{caporder}
For $r\ge3$ the conclusion of Theorem~\ref{pair} fails for some $W$ satisfying
\eqref{rows} and $W_{xy}\le1+1/(r-2)$. Thus the optimal universal excess
above one is also of order $1/r$.
\end{prop}
\begin{proof}
Give each coordinate the uniform law on $r-1$ colors. Let the density be zero when
two colors agree and $(r-1)/(r-2)$ when they differ. These rows sum to one
against the uniform law. A joint law would make all $r$ colors distinct almost
surely, which is impossible. Theorem~\ref{pair} gives the matching lower bound.
\end{proof}

\section{Other fractional decompositions}\label{fractional}
The results of this section are short deductions from Theorems~\ref{graph}
and~\ref{pair}. As before, $D$ is either $D_r$ or $\Dhar$.

\begin{cor}[Graphs without parts]\label{noparts}
Let $r\ge3$. Every graph $G$ on $n$ vertices with minimum degree at least
$(1-1/D)n$ has a fractional $K_r$-decomposition.
\end{cor}
\begin{proof}
Take $r$ copies of $V(G)$ and join $(x,i)$ to $(y,j)$ precisely when $i\ne j$
and $xy\in E(G)$. The resulting $r$-partite graph is locally balanced, and $(x,i)$
has $\deg_G(x)$ neighbors in each other part. Apply Theorem~\ref{graph}. Since
$G$ has no loops, every transversal clique projects to a copy of $K_r$ in $G$.
Give each copy the total weight of the cliques above it. An edge of $G$ has
$r(r-1)$ lifts, each of load one, so dividing all weights by $r(r-1)$ gives
load one on every edge.
\end{proof}
The construction and this deduction are Montgomery's~\cite{partite}, and only the input
bound is new. The result has the same order $1/r$ as the theorem of~\cite{ordinary},
where the deficit is $1/(100r)$ for $r\ge4$. We do not claim the best constant for graphs without parts.

\begin{cor}[Transversal patterns]\label{patterns}
Let $G$ be as in Theorem~\ref{graph}, and let $F$ be a graph with at least one
edge and at most $r$ vertices.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[\textup{(a)}] $G$ has a fractional decomposition into copies of $F$ that meet
every part at most once.
\item[\textup{(b)}] Fix an injection $\varphi$ from $V(F)$ to the set of parts. The edges of
$G$ between the parts $\varphi(u)$ and $\varphi(v)$, over all $uv\in E(F)$,
have a fractional decomposition into copies of $F$ in which each $u$ lies in $\varphi(u)$.
\end{enumerate}
\end{cor}
\begin{proof}
Let $s=|V(F)|$ and take the clique weights of Theorem~\ref{graph}. For (a), consider
all injections of $V(F)$ into the vertex set of a clique. A fixed edge of the
clique is the image of an edge of $F$ under exactly
\[
 M=2|E(F)|\,\frac{(r-2)!}{(r-s)!}
\]
of them. Give each resulting copy of $F$ the clique weight divided by $M$ and add over
all cliques and injections. Every edge of $G$ then has load one. For (b), keep in each clique only the copy of $F$
prescribed by $\varphi$, at full weight. Each edge in a required pair of parts
retains its load, and no other edge is used.
\end{proof}
If the parts are regarded as vertex colors, these copies are rainbow. The bound
on $|V(F)|$ is forced, since a copy meeting every part at most once has at most $r$ vertices.

\para{Bounded clique weights.}
The weights in Theorem~\ref{graph} can be taken to be at most $C_r\,n^{2-r}$, where
$C_r$ depends only on $r$. To see this, compare the law $\PP$ of Theorem~\ref{pair}
with the product law. For $r=3$ its density is
$W_{xy}W_{xz}W^x_{yz}\le(8/7)^2(1+w/R)<2$, because $1/a-R/w\le5$ and
$1/a\ge7$ give $w/R\le1/2$. For larger $r$, the law conditioned
on $x\in X_1$ is bounded by induction relative to the product of the laws
$W_{xy}\,dy$, each of which has density at most $8/7$. Hence
$\PP(t)\le C'_r\prod_i\mu_i(t_i)$ for some $C'_r$. In the graph application
$\mu_i(x)\le n/m_0$ and $m_0\ge(1-1/D)n^2$, so
$m_0\PP(t)\le C'_r\,m_0(n/m_0)^r\le C_r\,n^{2-r}$. This order is optimal. The total weight
is $m_0$ and there are at most $n^r$ transversals, so some clique
has weight at least $m_0/n^r\ge(1-1/D)n^{2-r}$.

\section{Exact decompositions and Latin squares}\label{integral}
The results of this section combine Theorem~\ref{pair} with an external theorem of
Barber, K\"uhn, Lo, Osthus and Taylor~\cite{bk}. They are proved here and are
not part of the Lean development.

\subsection{Exact decompositions at the harmonic threshold}
Let $\dd^*_{K_r}$ be the limsup over $n$ of the infimum
of sufficient fractional degree ratios for balanced $K_r$-divisible graphs, as in~\cite{bk}.
Their divisibility means exactly local balance. Corollary~1.6 of~\cite{bk} states that for
every $r\ge3$ and $\varepsilon>0$ there is an $n_0$ such that a locally balanced
$r$-partite graph with parts of size $n\ge n_0$ and
$\dd(G)\ge(\dd^*_{K_r}+\varepsilon)n$ has an edge partition into copies of $K_r$. Put
\[
 \Er=\Dhar-\tfrac12=8r-\tfrac{17}2+4H_r .
\]
\begin{cor}[Exact decomposition]\label{integralgraph}
Fix $r\ge4$. For all sufficiently large $n$, every locally balanced $r$-partite graph
with parts of size $n$ and
$\dd(G)\ge(1-1/\Er)n$ has an edge partition into copies of $K_r$. In particular
the deficits $1/\Dhar$ and $1/(9r-8)$ suffice.
\end{cor}
\begin{proof}
Write $B=\BH$, so $\Dhar=2B+2$ and $\Er=2B+\frac32$. By \eqref{sharp},
\[
 \dd^*_{K_r}\le\sqrt{\frac B{B+1}} .
\]
Direct expansion gives
\[
 \frac1{(1-1/\Er)^{-2}-1}=\frac{(\Er-1)^2}{2\Er-1}=B+\frac1{8(2B+1)}>B .
\]
Hence $(1-1/\Er)^{-2}<1+1/B$, and the number
\[
 \xi=\Bigl(1-\frac1{\Er}\Bigr)-\sqrt{\frac B{B+1}}
\]
is positive. It depends only on $r$. Thus $\dd(G)\ge(\dd^*_{K_r}+\xi)n$, and
Corollary~1.6 of~\cite{bk} with $\varepsilon=\xi$ applies. The last claim holds because
$\Er<\Dhar<9r-8$ by the proof of Theorem~\ref{order}.
\end{proof}
The positive margin $\varepsilon$ required by the external theorem is paid for entirely
by the slack in \eqref{sharp}, so none of the harmonic deficit is lost. The threshold
$n_0$ is not explicit. Under the hypotheses of Corollary~\ref{integralgraph}, the proof of
Corollary~\ref{patterns}(b) also gives an exact edge partition into the prescribed copies of $F$.

\subsection{Partial mutually orthogonal Latin squares}
Use one $n\times n$ grid and $r-2$ colors, each with its own alphabet of
$n$ symbols. Each cell can have at most one symbol of each color. In a
partial Latin square a symbol cannot repeat in a row or column. Mutual
orthogonality means that no pair of symbols of different colors occurs
together in two cells. Count a cell as occupied if it carries \emph{any}
color, counting it once even when several colors are present. The load is
the largest occupied-cell count in any row or column or occurrence count
of any one colored symbol.

\begin{cor}[Partial MOLS]\label{mols}
Fix $r\ge4$ and let $n$ be sufficiently large. Every such system of load at most
\[
 \beta_r n,\qquad \beta_r=\frac1{\Dhar}\Bigl(1-\frac{r-1}{\Dhar}\Bigr),
\]
extends to $r-2$ mutually orthogonal Latin squares. If every occupied cell already carries
all colors, load $n/\Er$ suffices, and in particular $n/\Dhar$ and $n/(9r-8)$. Moreover
\[
 \beta_r>\frac8{9(9r-8)}>\frac1{2(9r-8)},\qquad
 \beta_r\ge\frac1{10r},\qquad
 \beta_r=\Bigl(\frac7{64}+o(1)\Bigr)\frac1r\quad(r\to\infty).
\]
\end{cor}

The simple loads $n/(10r)$ and $n/(2(9r-8))$ are thus always admissible. The general reduction
in~\cite[Corollary 3.2]{bk} has the same two cases, and it loses a
factor four when some cells are partly filled. Here the greedy step may use the
whole degree allowance, and the loss is only the factor $1-(r-1)/\Dhar\ge7/8$. The
arXiv text of that corollary defines the load via $\beta n$ and divides by $n$ again in
the liminf, so we argue directly from Corollary~\ref{integralgraph}.

\begin{proof}
Take $r$ parts of size $n$ for rows, columns and the colored alphabets.
Each occupied cell gives a clique on its row, column and specified symbols.
These cliques are edge-disjoint. Row--column pairs identify cells,
row--symbol and column--symbol pairs are unique by the Latin condition,
and symbol--symbol pairs are unique by orthogonality. Conversely a partition
of the complete partite graph into transversal cliques containing these
prescriptions fills each cell once and enforces all the required conditions.

Suppose first that every occupied cell is full, and delete its clique.
Each deletion costs each incident vertex one neighbor in each other part.
The remainder is locally balanced and has partite degree at least
$n-n/\Er$. Apply Corollary~\ref{integralgraph} and restore the deleted cliques.

In general write $D=\Dhar$ and $\ell=\lfloor n/\Er\rfloor$, and let $n\ge2D\Er$. Then
$n/\Er-n/D=n/(2D\Er)\ge1$, so $\ell>n/D$. There are
$q\le\beta_rn^2$ occupied cells. Extend their cliques one vertex at a time,
reserving the edges of all cliques, including those still to be processed.
Keep every vertex in at most $\ell$ current cliques. Initially it lies in at most
$\beta_rn<n/D<\ell$. Suppose a clique has no vertex in some part. Every clique has at most one
vertex there, so at most $q/\ell$ vertices of that part lie in $\ell$
cliques already. Each of the at most $r-1$ vertices selected for this clique lies in at most $\ell$
cliques, and so its reserved edges exclude at most $\ell$ vertices of the part. An
admissible vertex exists if
\begin{equation}\label{greedy}
 q<\ell\bigl(n-(r-1)\ell\bigr).
\end{equation}
The function $x(n-(r-1)x)$ is strictly increasing for $x\le n/(2(r-1))$. It equals
$\beta_rn^2$ at $x=n/D$, and $n/D<\ell\le n/\Er<n/(2(r-1))$.
This proves \eqref{greedy}. Adding the vertex keeps the cliques edge-disjoint and
every vertex in at most $\ell$ of them.

When all cliques are full, delete them. The remaining partite graph is locally balanced
with partite degree at least $n-\ell\ge(1-1/\Er)n$. Apply Corollary~\ref{integralgraph} and
restore the cliques. The unique clique on each row--column edge now
extends the prescribed cell.

It remains to estimate $\beta_r$. The function $x(1-(r-1)x)$ increases for
$x\le1/(2(r-1))$, and $1/(9r-8)<1/D\le1/(8(r-1))$. Since $(r-1)/(9r-8)<1/9$, the
first bound follows. For the second, $D\ge8(r-1)$ gives $\beta_r\ge7/(8D)$. Also
$H_r\le\int_2^{r-1}dt/t=\log\frac{r-1}2\le\frac{r-1}{2e}$, because $\log x\le x/e$.
Hence $D\le(8+2/e)(r-1)<35r/4$, and $\beta_r\ge1/(10r)$.
The asymptotic formula follows from $D=8r+O(\log r)$.
\end{proof}
The proof shows more. Fix $r\ge4$, let $n$ be sufficiently large and put
$\ell=\lfloor n/\Er\rfloor$. If the initial load is at most $\ell$ and the total number $q$
of occupied cells satisfies \eqref{greedy}, then the system can be completed.

\subsection{Transversal designs and orthogonal arrays}
A $\TD_\lambda(r,n)$ is a multiset of transversals in which each cross-part
pair occurs $\lambda$ times. Writing the transversals as rows gives the
equivalent strength-two array $\OA(\lambda n^2,r,n,2)$, since each pair
of columns displays each ordered pair of symbols exactly $\lambda$ times.

\begin{cor}[Layered completion]\label{design}
For $r,n$ as in Corollary~\ref{mols} and any integer $\lambda\ge1$, suppose
the prescribed transversals split into $\lambda$ layers. Within each layer
no cross-part pair repeats and each point occurs at most $n/\Er$ times.
Then they extend to a $\TD_\lambda(r,n)$. In particular $n/\Dhar$ and $n/(9r-8)$
occurrences are allowed.
\end{cor}
\begin{proof}
Use the first two parts as grid axes in each layer and apply the full-cell
case of Corollary~\ref{mols}. Superpose the $\lambda$ completions, counting
multiplicities. Empty layers are allowed. This proves existence as well.
\end{proof}

Different layers may share blocks. The assertion requires a partition into
layers satisfying the given hypotheses. A bound of $\lambda$ on pair
multiplicities alone does not supply such a partition. For example, take
$r=4$, $\lambda=2$ and the three transversals
\[
 (0,0,0,0),\qquad(0,0,1,1),\qquad(0,1,0,1).
\]
No cross-part pair occurs three times, but each two transversals agree
in two positions. They require three separate layers even for arbitrarily
large alphabets. This example concerns the layering hypothesis only.

\section{Two reformulations}\label{reform}
\subsection{Exactness for pair data}
For finite alphabets use the level-two Sherali--Adams convention of local
distributions on sets of at most two coordinates~\cite{sa}. Thus a feasible
point consists of singleton laws $\mu_i$ and pair tables $\pi_{ij}$, with
nonnegative entries, the given singleton projections, and transpose symmetry.
Let $\SA$ be this set and $\mathcal M$ the convex hull of the tables of
deterministic assignments. For either cap in Theorem~\ref{pair}, define
\[
 \mathcal C_B=\{(\mu,\pi):\
 \pi_{ij}(x,y)\le(1+1/B)\mu_i(x)\mu_j(y)
 \text{ for all }i\ne j,x,y\}.
\]
\begin{cor}\label{exact}
For $r\ge3$ one has $\SA\cap\mathcal C_B=\mathcal M\cap\mathcal C_B$.
\end{cor}
\begin{proof}
A distribution on assignments gives consistent tables. Conversely divide
each pair entry by the product of the singleton masses where positive
and put $W=1$ on pairs touching a zero atom. The entries there vanish by
consistency. Every row now satisfies \eqref{rows}, including zero rows.
Theorem~\ref{pair} expresses the tables as a mixture of assignments.
\end{proof}
For example, if the tables give no mass to forbidden pairs, every
positive-weight assignment in this mixture avoids them. For a sum of
pair costs the table value is the expected cost of this mixture. The
identity concerns realizability inside the cap, which can be nonlinear
in the singleton variables. It gives no unrestricted integrality claim.

\subsection{Copulas}
A copula here is a probability law on a unit cube with uniform
one-dimensional projections. For background on compatibility of bivariate
copulas see~\cite{copula}.
\begin{cor}
Suppose one bivariate copula is prescribed for each unordered pair of
$r\ge3$ coordinates. If their Lebesgue densities are bounded almost
everywhere by $1+1/B$, for either choice in Theorem~\ref{pair}, then they
are the bivariate projections of a common $r$-dimensional copula.
\end{cor}
\begin{proof}
Partition $[0,1]$ into $m$ equal intervals, assigning endpoints consistently.
Use interval labels with mass $1/m$ and pair densities $m^2$ times the
prescribed rectangle masses. The uniform projections give the row
conditions, and rectangle averages preserve the cap. Extend the labels
by Theorem~\ref{pair}. Given the labels, sample independently and uniformly
within the chosen intervals. The resulting measure has uniform singletons
and the correct masses on every pair of grid intervals.

By weak compactness of probability measures on the compact cube, take a
weakly convergent subsequence as $m\to\infty$. For any continuous function
on a pair of coordinates, the difference of its two integrals against the
lifted and prescribed pair laws is at most its modulus of continuity at
$\sqrt{2}/m$, by summing over the rectangles. Thus the limit has every
prescribed projection. No density assumption on the joint law is needed.
\end{proof}

\section{Formalization and verification}
The Lean 4.37.0 development uses Mathlib v4.37.0 and consists of 16 modules,
including the root \texttt{Pair}. It proves Theorem~\ref{pair}, Theorem~\ref{graph},
the obstruction at deficit $1/(r-1)$ and the order $\Delta(r)=\Theta(1/r)$.
The compiled modules were replayed by \texttt{leanchecker}
against the imported environment. In the table, prefix each name by
\texttt{PairExtension.} and each module by \texttt{Pair.}

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Result & Declaration & Module\\
\midrule
Triangle & \texttt{Link.triangle} & \texttt{Triangle}\\
Theorem~\ref{pair}, linear & \texttt{pairExtensionLinear} & \texttt{Thresholds}\\
Theorem~\ref{pair}, harmonic & \texttt{pairExtensionHarmonic} & \texttt{Thresholds}\\
Theorem~\ref{graph}, linear & \texttt{Partite.decompositionLinear} & \texttt{Decomposition}\\
Theorem~\ref{graph}, harmonic & \texttt{Partite.decompositionHarmonic} & \texttt{Decomposition}\\
Obstruction degree & \texttt{Partite.coloredDegree} & \texttt{Obstruction}\\
Nonexistence & \texttt{Partite.noDecomposition} & \texttt{Obstruction}\\
Linear and obstruction bounds & \texttt{Partite.deficitBounds} & \texttt{Order}\\
Asymptotic order & \texttt{Partite.optimalOrder} & \texttt{Order}\\
\bottomrule
\end{tabular}
\end{center}

The only axioms reported for these declarations are
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
A separate file restates the definitions and six main statements using Mathlib alone, and
Lake Comparator confirms that the development proves exactly those statements. The
distribution contains the commands and transcripts.

The following parts are proved only in the text. They are the slightly stronger condition
\eqref{sharp}, the comparison of $\Dhar$ with $D_r$, Proposition~\ref{caporder} and all
of Sections~\ref{fractional}--\ref{reform}. Among these, only
Corollaries~\ref{integralgraph}--\ref{design} and the remarks after them rely on the external theorem
of~\cite[Corollary 1.6]{bk}. A script in the distribution checks in exact rational arithmetic
the polynomial identities of Sections~\ref{operator}--\ref{induction}, the inequalities of
Section~\ref{integral} and the entries of Table~\ref{compare}.

\subsection*{Acknowledgements}
James Kurz used AI assistance in developing the argument, checking estimates,
writing Lean proofs and preparing the exposition. The formalization relies
on Lean and Mathlib.


\begingroup\small
\begin{thebibliography}{99}
\raggedright\setlength{\itemsep}{2pt}
\bibitem{ab} J. Allsop, C. Bowtell, T. Lesgourgues and K. Petrova.
Improved bounds on completion of partial Latin squares. Preprint, 2026. \arx{2609.37877}.
\bibitem{bk} B. Barber, D. K\"uhn, A. Lo, D. Osthus and A. Taylor.
Clique decompositions of multipartite graphs and completion of Latin squares.
\emph{J. Combin. Theory Ser. A} \textbf{151} (2017), 146--201. \arx{1603.01043}.
\bibitem{bd} F. C. Bowditch and P. J. Dukes.
Fractional triangle decompositions of dense 3-partite graphs.
\emph{J. Comb.} \textbf{10} (2019), 255--282. \arx{1510.08998}.
\bibitem{dhlp} M. Delcourt, C. Henderson, T. Lesgourgues and L. Postle.
Beyond Nash-Williams: Counterexamples to clique decomposition thresholds for
all cliques larger than triangles. \emph{Proc. Amer. Math. Soc.} \textbf{154}
(2026), 4107--4125. \arx{2508.20819}.
\bibitem{copula} F. Durante, E. P. Klement and J. J. Quesada-Molina.
Bounds for trivariate copulas with given bivariate marginals.
\emph{J. Inequal. Appl.} \textbf{2008} (2008), 161537. \arx{0711.2409}.
\bibitem{gklmo} S. Glock, D. K\"uhn, A. Lo, R. Montgomery and D. Osthus.
On the decomposition threshold of a given graph.
\emph{J. Combin. Theory Ser. B} \textbf{139} (2019), 47--127. \arx{1603.04724}.
\bibitem{gklo} S. Glock, D. K\"uhn, A. Lo and D. Osthus.
The existence of designs via iterative absorption: hypergraph $F$-designs
for arbitrary $F$. \emph{Mem. Amer. Math. Soc.} \textbf{284} (2023), no.~1406. \arx{1611.06827}.
\bibitem{kellerer} H. G. Kellerer.
Verteilungsfunktionen mit gegebenen Marginalverteilungen.
\emph{Z. Wahrscheinlichkeitstheorie verw. Geb.} \textbf{3} (1964), 247--270.
\href{https://doi.org/10.1007/BF00534912}{doi:10.1007/BF00534912}.
\bibitem{companion} J. Kurz.
The optimal exponent for fractional clique decompositions of hypergraphs.
Companion manuscript, 2026.
\bibitem{lsyz} S. Longbrake, M. Simkin, L. Yepremyan and M. Zheng.
An improved minimum degree threshold for fractional clique decompositions
in partite graphs. Preprint, 2026. \arx{2611.08432}.
\bibitem{partite} R. Montgomery.
Fractional clique decompositions of dense partite graphs.
\emph{Combin. Probab. Comput.} \textbf{26} (2017), 911--943. \arx{1603.01039}.
\bibitem{ordinary} R. Montgomery.
Fractional clique decompositions of dense graphs.
\emph{Random Structures Algorithms} \textbf{54} (2019), 779--796. \arx{1711.03382}.
\bibitem{sa} H. D. Sherali and W. P. Adams.
A hierarchy of relaxations between the continuous and convex hull representations
for zero-one programming problems. \emph{SIAM J. Discrete Math.} \textbf{3}
(1990), 411--430. \href{https://doi.org/10.1137/0403036}{doi:10.1137/0403036}.
\bibitem{vorobev} N. N. Vorob'ev.
Consistent families of measures and their extensions.
\emph{Theory Probab. Appl.} \textbf{7} (1962), 147--163.
\href{https://doi.org/10.1137/1107014}{doi:10.1137/1107014}.
\end{thebibliography}
\endgroup
\end{document}